\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On Godefroy's subspace counting problem},pdfauthor={Samir Hamad}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\K}{\mathbb K}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\gH}{\gamma_2}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\supp}{supp}
\begin{document}
\title[On Godefroy's subspace counting problem]{On Godefroy's subspace counting problem}
\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{23, December 2026}
\begin{abstract}
We give a proof that a separable Banach space with only finitely many
isomorphism classes of infinite-dimensional closed subspaces is Hilbertian.
A spectral argument using the Hilbert space factorization norm rules out
simultaneous $d_2$-minimality and $d_2$-hereditary indecomposability.
In the unconditional case a bound on the least possible block dimensions
of unconditional decompositions implies an embedding result for sequences
of finite-dimensional Hilbert spaces. Finite products of these sequences
yield a contradiction by testing block diagonal operators on coordinate
lines and planes.
\end{abstract}
\maketitle

\section{Introduction}

We work over $\K=\R$ or $\C$. Isomorphisms are bounded linear bijections
with bounded inverse. We call a space Hilbertian if it is isomorphic
to a Hilbert space. Subspaces are closed, and all spaces counted up to
isomorphism are infinite-dimensional. The following is the finiteness
version of the question of Godefroy recorded in \cite{FR,CCF}.

\begin{theorem}\label{main}
Every separable non-Hilbertian Banach space contains infinitely many
pairwise nonisomorphic infinite-dimensional closed subspaces.
\end{theorem}

For a finite-dimensional normed space $F$ let $d_2(F)$ be its
Banach--Mazur distance to $\ell_2^{\dim F}$ over the same field.
A space is Hilbertian precisely when these distances are bounded
on its finite-dimensional subspaces. Indeed, uniformly comparable
Euclidean norms give a Hilbert norm by taking an ultralimit of their
squares along the directed set of finite-dimensional subspaces, using
an ultrafilter containing every final segment.

Following Cuellar Carrera, de Rancourt and Ferenczi \cite{CCF}, a
non-Hilbertian space is $d_2$-minimal if it embeds isomorphically into
each of its non-Hilbertian subspaces. It is $d_2$-HI if it contains
no topological direct sum of two non-Hilbertian subspaces.

\subsection*{Reduction}
Suppose Theorem~\ref{main} fails. Among the non-Hilbertian subspaces of
a counterexample choose $W$ minimizing the number of isomorphism classes
of its non-Hilbertian subspaces, including its own class. Every
non-Hilbertian subspace of $W$ realizes the same list, so $W$ is
$d_2$-minimal. Each non-Hilbertian subspace of a $d_2$-minimal space is
itself $d_2$-minimal, by restriction of embeddings.

We use three results from the literature. A space with only finitely
many classes is non-ergodic in the sense of Ferenczi and Rosendal
\cite{FR}, since a reduction of eventual equality on $2^\N$ to
isomorphism would give continuum many classes. Thus the results apply
also to all subspaces under consideration.
\begin{enumerate}
\item By \cite[Theorem 6.23]{CCF}, $W$ has a non-Hilbertian subspace
with an unconditional basis or a subspace which is simultaneously
$d_2$-minimal and $d_2$-HI.
\item By \cite[Proposition 5.20]{CCF}, a $d_2$-minimal space embeds
into all its non-Hilbertian subspaces with a common distortion bound.
\item By Cuellar Carrera \cite{CC}, or \cite[Theorem 1.14]{CCF},
non-ergodic separable spaces have finite cotype.
\end{enumerate}
The authors of \cite{CCF} state in their introduction that their
results carry over to complex spaces. We give the field changes
in the arguments below explicitly.

Section~\ref{spectral} rules out the second alternative, addressing
\cite[Conjecture 6.26]{CCF}. In the first alternative we obtain a
$d_2$-minimal space $X$ with an unconditional basis. The rest of the proof
uses only uniform $d_2$-minimality, finite cotype and the finiteness
assumption on subspaces of $X$.

The key point in the unconditional case is uniformity across infinitely
many finite families. Among subspaces admitting an unconditional
decomposition into blocks of bounded dimension, finitely many
isomorphism classes give a common bound on the dimensions needed.
In Section~\ref{diagsec} we translate this bound into
an inequality between rows of an array after a choice of one permutation
per column. Section~\ref{gaussian} removes these permutations for
Gaussian arrays supported on vectors with sufficiently small coordinates.
This permits us to replace each such vector by a whole Euclidean space.
Section~\ref{diffuse} chooses the dimensions and coordinate bounds
in the required order. Section~\ref{grid} uses the resulting spaces
to contradict the original bound on block dimensions.

\section{A spectral obstruction to hereditary indecomposability}\label{spectral}

\begin{proposition}\label{nohi}
A $d_2$-minimal space contains a topological direct sum of two
non-Hilbertian spaces.
\end{proposition}

\begin{proof}
Let $X$ be $d_2$-minimal. We first choose successive finite-dimensional
spaces $(E_i)$ forming a Schauder decomposition of their closed span $F$
in $X$, with $d_2(E_i)\to\infty$. Indeed, every finite-codimensional
subspace of $X$ is non-Hilbertian, so the distances of its finite-dimensional
subspaces to Hilbert space are unbounded. At each step we constrain all future
choices to the common kernel of a finite set of norm-one functionals
which $1/2$-norms the sum already chosen. This gives partial sum
projections of norm at most $2$.

The closed span of the even $E_i$ is non-Hilbertian. Hence there is
an isomorphic embedding of $X$ into this span. Restrict it to $F$ and
denote the resulting operator on $F$ by $T$. We first work over $\C$.
If $X$ is real, we complexify $F$, the decomposition and $T$, using
\[
  \norm{x+iy}=\sup_{\theta\in\R}\norm{x\cos\theta-y\sin\theta}.
\]
We retain the same notation. This preserves the lower bound of $T$
and the upper bounds for the projections. The complex distances of the
blocks are at least the original real distances, by restriction of
Hilbert norms to the real subspaces. Put $G_j=E_{2j-1}$ and $d_j=d_2(G_j)$.
The coordinate projections onto $G_j$ have a common bound $D$ and
annihilate the range of $T$.

\smallskip
\noindent\emph{The polynomial norm.}
For a map $A$ with finite-dimensional domain write
$\gH(A)=\inf\{\norm{V}\norm{U}:A=VU\}$, where the factorizations run
through finite-dimensional Hilbert spaces. This is a norm. For the
triangle inequality one rescales the factors of each summand to have
equal norms and uses their Hilbert direct sum. Composition on either
side costs at most the operator norm of the additional factor.
Moreover, one may replace the target by the range of $A$ without
changing $\gH(A)$, by restricting $V$ to the range of $U$. In particular,
if $L$ is bounded below by $c>0$ on the range of $A$, then
\[
 \gH(A)\le c^{-1}\gH(LA).
\]
For the inclusion of a finite-dimensional space $G$ into an ambient
space, the factorization norm equals $d_2(G)$.

On complex polynomials define
\[
 \nu(P)=\limsup_{j\to\infty}\frac{\gH(P(T)|_{G_j})}{d_j}.
\]
This is a seminorm with $\nu(1)=1$ and $\nu(P)\le\norm{P(T)}$.
Writing $P(z)=a_0+zQ(z)$ and applying the coordinate projections gives
$\abs{a_0}\le D\nu(P)$. If $\norm{Tx}\ge c\norm{x}$, then
\[
  \nu(Q)\le c^{-1}\nu(P-a_0)\le \tau\nu(P),
  \qquad \tau=(1+D)/c.
\]
Iteration bounds the coefficient of degree $l$ by $D\tau^l\nu(P)$.
Thus $\nu$ is a norm and point evaluation is continuous for
$\abs{z}<1/\tau$.

Multiplication by $z$ extends to a bounded operator $S$ of norm at most
$\norm{T}$ on the completion. Its spectrum contains the disk
$\abs{z}<1/\tau$, since evaluation at $z$ annihilates the range of
$S-z\id$ and takes the value $1$ on the constant $1$. Choose two points
$\lambda,\mu$ on the boundary of this spectrum lying on different rays
in the open upper half-plane, taking the outermost spectral point on
each ray. Each boundary point is an approximate eigenvalue. Indeed,
the resolvent norms diverge along any sequence in the resolvent set
tending to that point, and normalizing images of almost norming
vectors gives the assertion. Consequently, for either point, denoted
for now by $\lambda$, and every $\eta>0$, there is a polynomial $P$
with
\begin{equation}\label{spectralpoly}
  \nu(P)=1,\qquad \nu((z-\lambda)P)<\eta.
\end{equation}
Here we used density of the polynomials.

\smallskip
\noindent\emph{Approximate kernels.}
Write $L=T-\lambda\id$. For every bounded projection $Q$ onto a
finite-codimensional subspace of $F$, replacing $P(T)$ by $QP(T)$
in the definition of $\nu(P)$ does not affect the limit superior.
The same is true on replacing $LP(T)$ by $LQP(T)$ in the definition
of $\nu((z-\lambda)P)$. Indeed, for fixed $P,Q$ the differences
factor through a fixed finite-dimensional space with bounds independent
of $j$, and $d_j\to\infty$. If $L$ were bounded below by $b>0$
on the range of $Q$, we would have
$\nu(P)\le b^{-1}\nu((z-\lambda)P)$ for all $P$, contradicting
\eqref{spectralpoly}. Every finite-codimensional subspace is
complemented, so $L$ is bounded below on none of them.

It follows that in each finite-codimensional subspace and for every
$\eps>0$ we can find subspaces of arbitrarily large dimension on
which $L$ has norm at most $\eps$. To see this, choose successive
unit vectors $u_i$ with $\norm{Lu_i}\le\eps 2^{-i}/4$ using the
finite norming sets from the beginning of the proof. The coordinate
projections of this basic sequence have norm at most $4$.

\smallskip
\noindent\emph{Large Hilbertian distance in the approximate kernels.}
Fix a finite-codimensional subspace $Y$ of $F$, a bounded projection
$Q$ onto $Y$, and numbers $M>1$ and $\eps>0$. Choose $P$ as in
\eqref{spectralpoly} with $\eta=\eps/(128M)$. For arbitrarily large
$j$, the operator $A=QP(T)|_{G_j}$ satisfies
\[
 \gH(A)\ge d_j/2,\qquad \gH(LA)\le 2\eta d_j,\qquad
 \norm{A}\le K:=\norm{QP(T)}.
\]
Factor $LA=VH$ through a Hilbert space $H_1$ with
$\norm{V}\le1$ and $\norm{H}\le4\eta d_j$. Choose a finite set
of norm-one functionals which $1/2$-norms $A(G_j)$. Inside the
intersection of their kernels with $Y$ we can find an embedding
$B:H_1\to Y$ satisfying
\[
  \norm{u}\le\norm{Bu}\le2\norm{u},\qquad
  \norm{LBu}\le\eps\norm{Bu}.
\]
This follows from the preceding paragraph and Dvoretzky's theorem.

Set $J=A+\eps^{-1}BH$. The norming functionals give
$\norm{Ax}\le 2\norm{Jx}$, whence
\[
 \eps^{-1}\norm{Hx}\le\eps^{-1}\norm{BHx}\le3\norm{Jx},
 \qquad \norm{LJx}\le6\eps\norm{Jx}.
\]
The map $Jx\mapsto Ax$ is well defined and has norm at most $2$.
Factoring $A$ through $J(G_j)$ now gives
\[
 d_2(J(G_j))\ \ge\ \frac{\gH(A)}{2\norm{J}}
 \ \ge\ \frac{d_j}{4K+32\eta d_j/\eps}\ >\ M
\]
for a sufficiently large admissible $j$. Thus we have obtained
arbitrarily large Hilbertian distance while making the restriction
of $L$ arbitrarily small in any prescribed finite-codimensional subspace.

\smallskip
\noindent\emph{Separation.}
In the complex case put $q_\lambda(z)=z-\lambda$. In the real case
put $q_\lambda(z)=(z-\lambda)(z-\overline\lambda)$ and use the preceding
construction in the complexification of each prescribed real
finite-codimensional subspace. If $\lambda=a+ib$, then
\[
 b\operatorname{Im}z=(a\id-T)\operatorname{Re}z+
                 \operatorname{Re}(Lz).
\]
For $6\eps<b/2$ it follows that on $J(G_j)$,
\[
 \norm z\le 2\big(1+(|a|+\norm T)/b\big)\norm{\operatorname{Re}z}.
\]
The distance
to Hilbert space of a complex space equals that of its underlying
real space, as any admissible real inner product can be averaged
with its pullback by multiplication by $i$ to give the real part
of a Hermitian inner product with the same bounds. Hence
$\operatorname{Re}J(G_j)$ has arbitrarily large real Hilbertian
distance. On this space $q_\lambda(T)$ can be made arbitrarily small,
since
\[
 q_\lambda(T)\operatorname{Re}z
 =\operatorname{Re}\big((T-\overline\lambda\id)Lz\big).
\]

We now use the original scalar field. For either spectral point
$\xi\in\{\lambda,\mu\}$ and any $\delta>0$ we can form a non-Hilbertian
closed subspace $Y_\xi$ with $\norm{q_\xi(T)|_{Y_\xi}}\le\delta$.
Indeed, assemble finite-dimensional pieces of distance at least $i$
on which $q_\xi(T)$ has norm at most $\delta 2^{-i}/4$, imposing
the finite norming constraints used above. The individual projections
have norm at most $4$, so summation gives the desired bound.

The polynomials $q_\lambda,q_\mu$ are relatively prime. Write
$u q_\lambda+v q_\mu=1$ over the original field and put
$P_0=u(T)q_\lambda(T)$. Taking $\delta$ sufficiently small makes
$\norm{P_0|_{Y_\lambda}}$ and $\norm{(\id-P_0)|_{Y_\mu}}$ at most
$1/4$. For $y\in Y_\lambda$ and $z\in Y_\mu$ this gives
\[
 \tfrac12(\norm{y}+\norm{z})
 \le \big(\norm{P_0}+\norm{\id-P_0}\big)\norm{y+z}.
\]
The two subspaces therefore form a topological direct sum in $X$.
\end{proof}

\section{Unconditional decompositions and diagonal operators}\label{diagsec}

For the remainder of the proof let $X$ be the space given by the reduction
and Proposition~\ref{nohi}. Fix an equivalent norm making its normalized
basis $(e_j)$ $1$-unconditional for all scalar multipliers of modulus at
most one. We use lattice notation for absolute values and coordinate
products. Write $X^m$ for the maximum norm product of $m$ copies.

Every $X^m$ embeds into $X$. Indeed, each coordinate tail is
non-Hilbertian. Choose successive finite intervals whose coordinate
spans have Hilbertian distances tending to infinity, by approximating
finite-dimensional subspaces of tails. Distribute them cyclically among
$m$ disjoint sets. Each resulting coordinate space is non-Hilbertian
and contains a copy of $X$. The coordinate projections are contractive,
which gives the assertion.

A sequence of finite-dimensional subspaces of $Y$ is an unconditional
finite-dimensional decomposition (UFDD) if each $y\in Y$ has a unique
unconditionally convergent expansion with one term in each subspace.
For a space admitting a UFDD with bounded block dimensions,
let $s(Y)$ be the least possible integer bound on those dimensions.
This is an isomorphism invariant. There is a finite integer $s$ bounding
all the finite values of $s(Y)$ for infinite-dimensional subspaces
of all the $X^m$, by the preceding paragraph and our finiteness
assumption. The basis of $X$ gives $s(X)=1$. Fix throughout
\begin{equation}\label{parameters}
 k=s+1\ge2,\qquad q=k+1,\qquad
 H_0=\{z\in\K^q:\ \textstyle\sum_{r=1}^q z_r=0\}.
\end{equation}
We use the maximum norm on $H_0$. The use of block dimensions as
invariants is motivated by Anisca's method \cite{An}. We include
the operator argument needed here.

\subsection{Two lattice estimates}
Let $p<\infty$ be a cotype exponent for $X$, with constant $C_p$.
In particular, for finitely many disjoint vectors $u_i$ we have
\begin{equation}\label{disjcotype}
 \big(\textstyle\sum_i\norm{u_i}^p\big)^{1/p}
 \le C_p\norm{\textstyle\sum_i |u_i|}.
\end{equation}
The same holds in each fixed $X^m$ with a possibly different constant.
For a random subset $A$ of the coordinates with inclusion probabilities
at most $\rho$, and a fixed finitely supported $b\ge0$, we have
\begin{equation}\label{thin}
 \E\norm{b\mathbf1_A}\le C\rho^{1/p}\norm b .
\end{equation}
For $0<\rho\le1/2$ take $l=\lfloor1/\rho\rfloor$ independent copies
$A_i$ and put $B_i=A_i\setminus\bigcup_{h<i}A_h$. Conditionally on
$A_i$, each of its coordinates survives with probability at least
$(1-\rho)^{l-1}\ge1/4$. Jensen's inequality and monotonicity give
$\E\norm{b\mathbf1_{B_i}}\ge \tfrac14\E\norm{b\mathbf1_A}$.
By H\"older and \eqref{disjcotype},
$\sum_i\norm{b\mathbf1_{B_i}}\le l^{1-1/p}C_p\norm b$.
Summing the lower bounds gives \eqref{thin}. The remaining
values of $\rho$ are immediate.

It follows by summing dyadic level sets that if
$\sup_j(\E|\xi_j|^{2p})^{1/(2p)}\le D$ then
\begin{equation}\label{multiplier}
 \E\norm{(b_j\xi_j)_j}\le C' D\norm b .
\end{equation}
Indeed, for $D=1$ the part above level $2^h$, $h\ge0$, contributes
at most $C 2^{h+1}2^{-2h}\norm b$ to the corresponding dyadic bound.
No independence between coordinates is required. In particular for
standard real Gaussian coordinates $g_j$,
\begin{equation}\label{gaussmean}
 c_0\norm b\le\E\norm{g b}\le C_0\norm b,\qquad
 c_0=\E|g_1|,\quad C_0\ge1.
\end{equation}
The lower bound follows by taking coordinatewise absolute values
and using Jensen's inequality.

We also need the double sign inequality, known as property $(\alpha)$.
For independent Rademacher families $(\varepsilon_i)$ and $(\delta_j)$,
scalars $|a_{ij}|\le1$ and any finite array in a fixed $X^m$,
\begin{equation}\label{alpha}
 \E\norm{\sum_{i,j}\varepsilon_i\delta_j a_{ij} y_{ij}}
 \le C_m\E\norm{\sum_{i,j}\varepsilon_i\delta_j y_{ij}}.
\end{equation}
To see this take $b=(\sum_{i,j}|y_{ij}|^2)^{1/2}$ coordinatewise.
Two applications of the scalar Khintchine inequality, with Minkowski's
inequality for the intermediate square function, bound the $2p$-moment
norm at each coordinate on the left by a constant times that coordinate
of $b$. Thus \eqref{multiplier} bounds the left side by $C\norm b$.
On the right the second moment norm is exactly $b$ coordinatewise
and the fourth moment norm is at most a constant times $b$ by the same
argument. Interpolation gives the reverse first moment estimate,
then Jensen gives the desired lower bound. Coordinate truncation
removes the finite support restriction.

\begin{lemma}\label{operator}
Suppose $Y\subset X^m$ has a UFDD $(Z_i)$ with every block of
dimension $k$. There is a bounded operator $T$ on $Y$ preserving every
$Z_i$ and satisfying
\[
 \dist(T|_{Z_i},\K I_{Z_i})\ge 1/(4k^2)\qquad\text{for every }i .
\]
\end{lemma}
\begin{proof}
Let $P_i$ be the block projections and let $Q_j$ be the projections
of a second UFDD of dimensions at most $s<k$. For fixed $i$, the
operators $A_{ij}=P_iQ_j|_{Z_i}$ sum to the identity in operator norm.
Each has rank less than $k$. Testing on a unit vector in its kernel
gives $\norm{A_{ij}-\lambda I}\ge|\lambda|$, whence
$\dist(A_{ij},\K I)\ge\norm{A_{ij}}/2$.
For some finite initial segment of the sum the norms of the $A_{ij}$
sum to at least $1/2$. In the quotient of $\mathcal L(Z_i)$ by the
scalars choose an Auerbach basis. Some coordinate functional has sum
of absolute values on the corresponding quotient vectors at least
$1/(4k^2)$, since the quotient dimension is $k^2-1$. Choosing signs
or phases for that functional gives scalars $c_{ij}$ of modulus at most
one, finitely supported in each row, for which
$\sum_j c_{ij}A_{ij}$ has the required distance.

These block operators define a bounded $T$. For a finite set of rows
and sufficiently many columns apply \eqref{alpha} to $y_{ij}=Q_jP_i x$.
The right side is bounded by a constant times $\norm x$ by the two
unconditional decompositions. Apply
$(\sum_i\varepsilon_iP_i)(\sum_j\delta_jQ_j)$ to the random sum on
the left and take expectation. This yields
$\sum_{i,j} c_{ij} P_iQ_jP_i x$ with a bound independent of the
finite set of rows. This proves boundedness on the algebraic sum
and hence on $Y$.
\end{proof}

\subsection{A uniform comparison after permutations}
A tail below means the span of $e_j$ with $j$ beyond a fixed cutoff.
We will use rows indexed by $r\in\{1,\ldots,q\}$ and columns indexed
by $t$. Write $(\mathbf e_r)$ for the coordinate vectors in $\K^q$.

\begin{lemma}\label{permute}
Fix $0<c\le1\le C$. There exist a tail of $X$ and a constant $D\ge1$
with the following property. Let $(u_{rt})$ be any finite array of
finitely supported vectors in that tail such that $c\le\norm{u_{rt}}\le C$
and the sets $\bigcup_{r=1}^q\supp u_{rt}$ are disjoint as $t$ varies.
For each $t$ one can interchange row $1$ with a row $r(t)$ in that
column, allowing the identity, so that the resulting array $(v_{rt})$
satisfies
\begin{equation}\label{permdom}
 \norm{\sum_t a_t v_{1t}}\le D\max_{2\le r\le q}
                     \norm{\sum_t a_t v_{rt}}
 \quad\text{for all scalars }a_t.
\end{equation}
\end{lemma}
\begin{proof}
The cells
$Z_t=\{(z_r u_{rt})_{r=1}^q:z\in H_0\}$ in $X^q$ form a
$1$-unconditional decomposition of their span.
On some tail every such finite family admits a block diagonal
operator as in Lemma~\ref{operator} with a common upper norm bound.
Otherwise we can choose successive finite families requiring norm
greater than $1,2,\ldots$, each beyond all preceding supports.
Their concatenation is a $k$-dimensional UFDD of an infinite-dimensional
subspace of $X^q$. Restricting the operator of Lemma~\ref{operator}
to its individual finite families gives a contradiction.

In the coordinates of $H_0$, the resulting matrices $T_t$ stay uniformly
away from the scalars, since the cell identifications have distortion
at most $C/c$. The seminorm
\begin{equation}\label{stest}
 \max_{r,i,j\ {\rm distinct}}
       |(A(\mathbf e_i-\mathbf e_j))_r|
\end{equation}
on $\mathcal L(H_0)$ vanishes exactly on scalars. Indeed, each
functional $z\mapsto(Az)_r$ then vanishes on $\{z\in H_0:z_r=0\}$,
which is spanned by the tested differences with $i,j\ne r$. Thus
$(Az)_r=\lambda_r z_r$, and the sum-zero condition makes all the
$\lambda_r$ equal. By finite
dimensionality, for each $t$ we may choose a triple $(r,i,j)$ for
which the expression in \eqref{stest} is bounded below by a common
positive number. Group the columns by triples. On each group apply
the operator to the coefficients $a_t(\mathbf e_i-\mathbf e_j)$
and retain the output in row $r$. Coordinatewise contraction gives
for each such group $I$ the estimate
\[
 \norm{\sum_{t\in I}a_tu_{rt}}\le D_1
 \max_{h\in\{i,j\}}\norm{\sum_{t\in I}a_tu_{ht}},
\]
with $D_1$ independent of the array. Swap row $r$ with
row $1$ there. Each grouped input row sum is a coordinate restriction
of one of the new rows numbered $2,\ldots,q$. Summing over the finitely
many triples proves \eqref{permdom}.
\end{proof}

\section{Simultaneous Gaussian estimates}\label{gaussian}

We turn the comparison of permuted rows into an estimate for
unpermuted independent Gaussian rows. The permutation may depend on the
entire array. We account for this dependence before passing to an
infinite sequence.

For a positive finitely supported unit vector $w$ define
\[
 L(w)=\norm{\operatorname{diag}(w):\ell_2\to X}
       \le \sqrt{\norm{w}_\infty}.
\]
Indeed, for every dual unit vector $f$, the sequence $(w_j f_j)$
has $\ell_1$-norm at most one by unconditionality and supremum norm
at most $\norm{w}_\infty$. We take real Gaussians and initially use
the real coordinate span, even in a complex lattice.

We will use the bound $\E|f(g)-\E f(g)|\le 2L$ for an $L$-Lipschitz
function on a finite-dimensional Euclidean space and a standard
Gaussian vector $g$. For smooth $f$, join independent $g,g'$ by
$g\cos\theta+g'\sin\theta$ for $0\le\theta\le\pi/2$. At each time
the velocity is a standard Gaussian independent of the position.
Integration of the absolute derivative gives
$\E|f(g)-f(g')|\le(\pi/2)L$. Jensen's inequality and smoothing give
the stated bound.

\begin{lemma}\label{scalar}
There exist a coordinate tail, $a_0>0$, $A_0<\infty$ and $\rho>0$
such that the following holds for every finite sequence of disjoint
positive finitely supported unit vectors $w_1,\ldots,w_n$ there.
Write $L_t=L(w_t)$ and
$B(a)=\norm{\sum_t a_t w_t}$ for $a\in\R^n$. If
$\sum_{t=1}^n q^t L_t\le\rho$ and
\[
 R_r a=\sum_{t=1}^n a_t g_{rt}w_t,\qquad 1\le r\le k ,
\]
where the $g_{rt}$ are independent standard Gaussian vectors on
$\supp w_t$ acting by coordinatewise multiplication, then
\begin{align}
 \E\sup_{B(a)=1}\max_{1\le r\le k}\norm{R_r a}&\le A_0,\label{supper}\\
 \E\inf_{B(a)=1}\max_{1\le r\le k}\norm{R_r a}&\ge a_0.\label{slower}
\end{align}
\end{lemma}

\begin{proof}
Use Lemma~\ref{permute} with $c=c_0/2$, $C=2C_0$ from
\eqref{gaussmean}, and keep its tail and constant $D$.
Temporarily use $q=k+1$ rows. Write $G_t=(g_{rt})_{r=1}^q$ and
$G=(G_1,\ldots,G_n)$. Consider the nonnegative function
\[
 \Phi(G)=\sup_{B(a)\le1}
 \left(\norm{R_1 a}-D\max_{2\le r\le q}\norm{R_r a}\right).
\]
Its Lipschitz constant in variable $G_t$ is at most $(1+D)L_t$,
since $\abs{a_t}\le1$ on this ball.

For the purpose of choosing permutations, replace $g_{rt}w_t$ by
$w_t$ whenever its norm lies outside $[c,C]$. The expected norm of
each change is at most $C_1 L_t$ for a fixed $C_1$. Indeed the norm
has mean in $[c_0,C_0]$ and mean absolute deviation at most $2L_t$.
On the exceptional event its deviation is at least
$\min(c_0/2,C_0)$, and the change is bounded by the deviation plus
$1+C_0$. Lemma~\ref{permute} gives one swap $\sigma_t$ per column
for the modified array. Use the first admissible list in a fixed
ordering, a measurable choice since we only need the
inequality for real scalars and can test it on rational vectors.
Applying the same swaps to the original array yields
\begin{equation}\label{modified}
 \E\Phi(\sigma_1G_1,\ldots,\sigma_nG_n)
 \le (1+D)q C_1\sum_t L_t .
\end{equation}

To remove the swaps define $\Phi_t$ by integrating $\Phi$ in
variables $t+1,\ldots,n$ against the original independent Gaussian
laws. Thus $\Phi_0=\E\Phi(G)$. For each \emph{fixed} list
$\pi_1,\ldots,\pi_t$ of allowed swaps the difference
\[
 \Phi_t(\pi_1G_1,\ldots,\pi_tG_t)
 -\Phi_{t-1}(\pi_1G_1,\ldots,\pi_{t-1}G_{t-1})
\]
has conditional mean zero given $G_1,\ldots,G_{t-1}$, by invariance of
the law of $G_t$. Its conditional mean absolute value is at most
$2(1+D)L_t$. The maximum of the absolute values over all $q^t$
lists therefore has expectation at most $2(1+D)q^t L_t$.
This bounds the difference for the random list too, even though its
first $t$ choices may use all the later columns. Telescoping along
that list and using \eqref{modified} gives
\begin{equation}\label{phi}
 \E\Phi(G)\le C_2\sum_t q^t L_t .
\end{equation}

Choose $\rho$ so that the last bound is at most $c_0/2$.
Condition on row $1$. For each $B(a)=1$, the mean of the maximum
over the other rows is at most $kC_0$, by \eqref{gaussmean} and
disjointness. Thus
\[
 \sup_{B(a)=1}\norm{R_1a}
 \le D k C_0+\E[\Phi\mid\text{row }1].
\]
This gives \eqref{supper} by summing the expectations for $k$ rows.
Conversely, condition on rows $2,\ldots,q$. For all $B(a)=1$,
\[
 c_0\le D\max_{2\le r\le q}\norm{R_r a}
                   +\E[\Phi\mid\text{rows }2,\ldots,q].
\]
The inequalities hold simultaneously by continuity from a countable
dense set. Taking the infimum and then expectation gives
\eqref{slower} with $a_0=c_0/(2D)$, after relabeling these $k$ rows.
\end{proof}

\subsection{The Gaussian comparison used below}
We recall the relevant form of the Gaussian comparison inequalities
of Sudakov--Fernique and Gordon \cite{Go}. For two centered real
Gaussian arrays $U_{v,f},V_{v,f}$ with finite index sets, write
$\Delta_U(i,j)=\E|U_i-U_j|^2$ for the squared increment, with
$i,j$ denoting pairs of indices. If $\Delta_U\le\Delta_V$ then
$\E\max U\le\E\max V$. If, in addition, the increments agree within
each fixed $v$, then
\begin{equation}\label{gordon}
 \E\min_v\max_f U_{v,f}\ \ge\ \E\min_v\max_f V_{v,f}.
\end{equation}
For clarity, these versions require no matching of individual variances.
For a smooth function $F$ with bounded first and second derivatives
and Hessian row sums zero, Gaussian integration by parts along
$\sqrt t\,U+\sqrt{1-t}\,V$ with independent arrays gives the derivative
of its expectation as
\[
 -\tfrac14\sum_{i,j}(\Delta_U(i,j)-\Delta_V(i,j))\,
         \E\,\partial_{ij}F .
\]
This follows by replacing the covariance difference in the usual
interpolation formula by minus half the increment difference, since
the diagonal variance terms cancel. The smooth maximum
$\beta^{-1}\log\sum_i e^{\beta x_i}$ has nonpositive mixed second
derivatives for $i\ne j$. For \eqref{gordon} use
\[
 F(x)=-\beta^{-1}\log\sum_v
                  \Big(\sum_f e^{\beta x_{v,f}}\Big)^{-1}.
\]
For distinct rows $v,v'$ its mixed derivative is
$\beta(\partial_{v,f} F)(\partial_{v',f'} F)\ge0$.
Both Hessians have zero row sums by translation equivariance.
Integration and $\beta\to\infty$ prove the statements. Compact index
sets with continuous finite-dimensional Gaussian representations
follow by finite nets and dominated convergence.

\begin{proposition}\label{amplify}
In the tail of Lemma~\ref{scalar}, suppose $(w_t)_{t\ge1}$ are disjoint
positive finitely supported unit vectors and $d_t$ are positive integers.
If
\begin{equation}\label{small}
 \sum_{t\ge1} q^t L_t\le\rho,\qquad
 \sum_{t\ge1}\sqrt{d_t}\,L_t\le a_0/2,
\end{equation}
then the completion $\mathcal B$ of the finitely supported families
$v_t\in\ell_2^{d_t}(\K)$ for the norm
\begin{equation}\label{Bnorm}
 \norm v_{\mathcal B}=\norm{\sum_t\norm{v_t}_2 w_t}_X
\end{equation}
embeds into $X^k$.
\end{proposition}
\begin{proof}
First take $1\le t\le n$ and real vectors. For $r\le k$ and
$j\in\supp w_t$ let $G_{rj}$ be independent standard Gaussian vectors
in $\R^{d_t}$. Define a random linear map $A$ into the real coordinate
part of $X^k$ by
\[
 (Av)_r(j)=w_t(j)\langle G_{rj},v_t\rangle
                \quad (j\in\supp w_t),
\]
and zero elsewhere. For $v$ on the unit sphere of \eqref{Bnorm}
and $f=(f_r)$ in the dual unit ball of the finite coordinate target,
put
\begin{align*}
 U_{v,f}&=f(Av),\\
 V_{v,f}&=\sum_{t,r}\sum_{j\in\supp w_t}
        f_r(j)w_t(j)\,g_{rj}\norm{v_t}_2+
                    \sum_t L_t\langle h_t,v_t\rangle.
\end{align*}
Here $g_{rj}$ are standard real scalar Gaussians and $h_t$ are standard
Gaussian vectors of dimensions $d_t$, all independent.
Let $b_t(f)=(f_r(j)w_t(j))_{1\le r\le k,\ j\in\supp w_t}$.
Its Euclidean norm is at most $L_t$, since
$\sum_r\norm{f_r}\le1$. With $V^0$ denoting just the first sum of $V$,
the difference of the squared increments of $U$ and $V^0$ at
$(v,f),(v',f')$ is
\[
 2\sum_t\langle b_t(f),b_t(f')\rangle
       \big(\norm{v_t}_2\norm{v'_t}_2-\langle v_t,v'_t\rangle\big)
 \ \le\ \sum_t L_t^2\norm{v_t-v'_t}_2^2 .
\]
Here we used $2(\norm x_2\norm y_2-\langle x,y\rangle)
=\norm{x-y}_2^2-(\norm x_2-\norm y_2)^2$.
The right side of the displayed inequality is the squared increment of
the independent second sum. Equality of increments holds when $v=v'$.

The mean supremum of the absolute value of the second sum is at most
$\sum_t L_t\sqrt{d_t}$ because $\norm{v_t}_2\le1$.
Maximizing $V^0$ in $f$ gives the maximum of the $k$ scalar row norms
from Lemma~\ref{scalar} at $a_t=\norm{v_t}_2$. Hence the two comparison
inequalities yield
\[
 \E\sup_{\norm v_{\mathcal B}=1}\norm{Av}\le A_0+a_0/2,\qquad
 \E\inf_{\norm v_{\mathcal B}=1}\norm{Av}\ge a_0/2.
\]
There is a realization with the infimum greater than
$\theta=a_0/(4A_0+2a_0)$ times the supremum, since the expected
difference is positive. Rescale its norm to one. In the complex case,
extend the real map complex linearly. Taking real and imaginary parts
is contractive for both coordinate norms, so the upper bound becomes
at most $2$ and the lower bound is at least $\theta/2$.

Finally each input coordinate has image supported in the same fixed
finite set in $X^k$ for every $n$ in which it occurs. A diagonal
subsequence thus converges on all input coordinates. The uniform
bounds pass to every finite sum and then to the completion.
\end{proof}

\section{Disjoint finite families with small coordinates}\label{diffuse}

To apply Proposition~\ref{amplify} we must specify how many vectors we
need, and the dimensions of their Hilbert spaces, before imposing the
coordinate bounds. Uniform $d_2$-minimality provides this order of
choices.

\begin{lemma}\label{flat}
For each $\delta>0$ and each coordinate tail there is a non-Hilbertian
subspace $Y$ in that tail spanned by disjoint positive finitely supported
unit vectors, such that $\norm y_\infty\le\delta\norm y$ for all $y\in Y$.
\end{lemma}
\begin{proof}
Fix an integer $m$ with $C_p m^{-1/p}\le\delta$. By
\eqref{disjcotype}, the normalization of every sum of $m$ distinct
basis vectors has maximum coordinate at most $\delta$. Any disjoint
sequence of these normalized sums satisfies the claimed estimate on
its span, since the norm dominates every coefficient.

If all such sequences in the tail had Hilbertian span, there would
be a further tail and a common equivalence constant to $\ell_2$ for
all finite disjoint families of the normalized sums there. Otherwise
concatenate successive families with constants tending to infinity.
A normalized unconditional sequence spanning a Hilbertian space is
equivalent to the $\ell_2$ basis, as is seen by averaging squared
Hilbert norms over signs, a contradiction.

For fixed $m$ the norms of the unnormalized sums lie in $[1,m]$.
Consequently sums with coefficients constant on disjoint $m$-sets
have norm equivalent to the Euclidean norm of the list of group
coefficients, with constants allowed to depend on $m$. Order the
magnitudes of any finite coefficient vector in decreasing order,
padding with zeros on fresh indices to make groups of size $m$.
Let $b_i,c_i$ be the maximum and minimum in group $i$. For the
corresponding vector $x$, lattice monotonicity gives
\[
 K^{-1}\norm c_2\le\norm x\le K\norm b_2,\qquad
 b_1\le\norm x,\qquad b_{i+1}\le c_i.
\]
Thus $\norm b_2$ is equivalent to $\norm x$. The Euclidean norm
of the original coefficients is between $\norm b_2$ and
$\sqrt m\norm b_2$. This makes the further tail Hilbertian, a
contradiction.
\end{proof}

\begin{lemma}\label{families}
For each $R>1$ there is an integer $M(R)$ such that in every tail
and for every $\delta>0$ there are $N\le M(R)$ disjoint positive
finitely supported unit vectors $w_i$ with $\norm{w_i}_\infty\le\delta$
whose span has $d_2>R$.
\end{lemma}
\begin{proof}
Let $K$ be the uniform embedding bound for $X$ in its non-Hilbertian
subspaces in the chosen equivalent norm. Choose a finite-dimensional
$F\subset X$ with $d_2(F)>4KR$ and set $n=\dim F$. Embed $F$ into
$Y$ from Lemma~\ref{flat} with distortion at most $K$. Truncating
in the disjoint basis of $Y$, we obtain an $n$-dimensional space
$E$ of distortion at most $2K$ from $F$, so $d_2(E)>2R$.

For completeness we give the disjoint approximation argument used
in the study of strongly asymptotic bases \cite{DFKO}. Use coordinates
in the disjoint basis of $Y$. For an Auerbach basis $y_1,\ldots,y_n$
of $E$, set $h_j=\max_i|y_i(j)|$. Then $\norm h_Y\le n$. For $h_j>0$
round $(y_i(j)/h_j)_{i=1}^n$ to a member of a fixed
$(4n^2)^{-1}$-net of the unit sphere of $\ell_\infty^n(\K)$.
Multiply back by $h_j$ to obtain vectors $y'_i$, with zeros at
$h_j=0$. Each error has norm at most $1/(4n)$, so the map
$y_i\mapsto y'_i$ differs from the inclusion by at most $1/4$ in
operator norm and has distortion less than $2$.

The $y'_i$ are combinations of the restrictions of $h$ to the
nonempty classes of this rounding. Normalize those restrictions
and return to the original coordinates of $X$. The resulting vectors
are positive, disjoint and finitely supported, and their maximum
coordinates are bounded by $\delta$ by Lemma~\ref{flat}. Their span
contains the image of $E$, so has distance greater than $R$.
The cardinality of the net gives $M(R)$ independently of $\delta$.
\end{proof}

For $l\ge1$ put $R_l=(l+1)^2$. Apply Lemma~\ref{families}
successively, in the tail of Lemma~\ref{scalar} and beyond each
previous family. Write the $l$-th family as $(w_{l,i})_{i=1}^{N_l}$
and, in the single enumeration by $t$, give each of these vectors
multiplicity $d_t=N_l^k$. The coordinate bounds can be chosen to
satisfy \eqref{small}. Indeed, before choosing family $l$ we know
$N_l\le M(R_l)$, hence also upper bounds on all its indices $t$ and
$d_t$. Explicitly, with $m_l=\sum_{h<l}N_h$ and $M=M(R_l)$, take
\[
 \sqrt{\delta_l}\le 2^{-l}\min\left\{
   \frac{\rho}{M q^{m_l+M}},\frac{a_0}{2M^{1+k/2}}\right\}.
\]
Since $L_t\le\sqrt{\delta_l}$ on this family, its contributions to
the two sums are at most $2^{-l}\rho$ and $2^{-l}a_0/2$, respectively.

In the resulting space $\mathcal B$ of Proposition~\ref{amplify} write
\[
 E_l(a)=\norm{\sum_{i=1}^{N_l} a_i w_{l,i}}_X .
\]
This is a normalized $1$-unconditional coordinate norm. On the Euclidean
unit sphere its maximum divided by its minimum exceeds $R_l$, since
the identity map already has distortion at least the Banach--Mazur
distance. Hence for each $l$ there is a nonnegative vector $a$
with $\norm a_2=1$ such that
\begin{equation}\label{extreme}
 E_l(a)>l+1\qquad\text{or}\qquad E_l(a)<(l+1)^{-1}.
\end{equation}

\section{The final obstruction}\label{grid}

The space $\mathcal B^q$ embeds into $X^{kq}$ and therefore into $X$.
In particular its subspaces have the same bound $s$ on all defined
values of $s(Y)$, and satisfy \eqref{alpha} by isomorphic invariance.
The latter follows by applying the embedding and its inverse to the
two random sums. Thus Lemma~\ref{operator} applies to subspaces of
$\mathcal B^q$ as well, by conjugating the operator under an embedding.
The positive lower bound for distance to scalars may change by a
fixed factor.

For family $l$ abbreviate $N=N_l$ and use the set
$\Omega_l=\{1,\ldots,N\}^q$. In copy $r$ of $\mathcal B$ let
$p_r$ be the outer index and use the other $k$ indices of $p$ as
the $N^k$ Hilbert coordinates. On that family the norm of an array
$(z_r(p))$ in row $r$ is exactly
\begin{equation}\label{rownorm}
 E_l\!\left(\left[\left(\sum_{p:\,p_r=i}|z_r(p)|^2\right)^{1/2}
                  \right]_{i=1}^{N}\right).
\end{equation}
At each $p$ take the cell with $(z_r(p))_{r=1}^q\in H_0$ and all
other entries zero. The closed span of all these cells, over every
$l$, has a $1$-unconditional decomposition into $k$-dimensional
blocks by \eqref{Bnorm}. Each cell is isometric to $H_0$.
Lemma~\ref{operator} gives a bounded block diagonal operator $T$,
say $\norm T=B_*$, whose matrices $T_{l,p}$ stay at a fixed
positive distance from the scalars. We derive a contradiction within
single families as $l\to\infty$. Write $T_p=T_{l,p}$ and use the
vector $a$ from \eqref{extreme}.

\subsection*{The case of a large norm}
Put $A=E_l(a)$ and choose a positive norming functional $f$ for $a$
in the dual coordinate norm. Then $\pi_i=a_i f_i/A$ defines a
probability on $\{1,\ldots,N\}$. Fix distinct $r,i,j\le q$ and set
$v=\mathbf e_i-\mathbf e_j$. On a line where only $p_r$ varies put
$z(p)=a_{p_r}v$, with zero elsewhere. Its norm is one by
\eqref{rownorm}, since rows $i,j$ each see just one Hilbert fiber.
The output in row $r$ gives
\[
 E_l\big((a_{p_r}(T_p v)_r)_{p_r=1}^N\big)\le B_* .
\]
Pair the coordinatewise absolute value with $f$ and average over
the other indices. This yields
\[
 \E_{\pi^{\otimes q}}\abs{(T_p v)_r}\le B_*/A .
\]
Summing over the finitely many triples, some $p$ has \eqref{stest}
at most $q^3 B_*/A$. That seminorm is equivalent to distance to
scalars on the finite-dimensional quotient.

\subsection*{The case of a small norm}
Now take $\pi_i=a_i^2$. Fix distinct $i,j\le q$ and put
$v=\mathbf e_i-\mathbf e_j$. On a plane where only $p_i,p_j$ vary
put $z(p)=a_{p_i}a_{p_j}v$, with zero elsewhere. Each of the two
nonzero rows has norm $E_l(a)$, because the inner Euclidean norm
removes the other factor. For every $r\notin\{i,j\}$ the output
in row $r$ lies in one Hilbert fiber, so
\[
 \sum_{p_i,p_j} a_{p_i}^2 a_{p_j}^2
             \abs{(T_p v)_r}^2\le B_*^2 E_l(a)^2 .
\]
Averaging over the remaining indices and using Cauchy--Schwarz
gives $\E_{\pi^{\otimes q}}\abs{(T_p v)_r}\le B_* E_l(a)$.
Again there is a $p$ with \eqref{stest} at most $q^3 B_* E_l(a)$.

\medskip
In either case there is a cell on which $T$ has distance to scalars
at most
$C(k)B_* /(l+1)$. This contradicts the uniform positive lower bound
and completes the proof of Theorem~\ref{main}. \hfill$\square$

\section*{Acknowledgments}

GPT-Astra 6.3 generated the entire manuscript, including the mathematical
arguments, proofs and \LaTeX{} source. The author's role was limited to providing the
prompts. The author contributed no original mathematical work or text.

\end{document}